\documentclass[11pt,letterpaper]{article}
\usepackage[nobackref]{mypaper}
\RequirePackage{amsmath,amsthm,amsfonts,amssymb,mathrsfs}
\RequirePackage{mathtools}
\newcommand{\F}{\ensuremath{\mathbb{F}}}
\newcommand{\eps}{\varepsilon}
\DeclarePairedDelimiter\floor{\lfloor}{\rfloor}
\DeclarePairedDelimiter\ceil{\lceil}{\rceil}
\usepackage{fancyhdr}
\newcommand{\ThreeNC}{\ensuremath{\mathsf{NC}^{0}_{3}}}
\newcommand{\ThreeAvoid}{\ensuremath{\ThreeNC\text{-}\mathsf{Avoid}}}
\definecolor{ink}{HTML}{182F48}
\definecolor{link}{HTML}{00635F}
\newcounter{procedure}
\crefname{procedure}{Algorithm}{Algorithms}
\Crefname{procedure}{Algorithm}{Algorithms}
\NewDocumentEnvironment{overviewalgorithm}{m m m +b}{%
  \par\addvspace{.85\baselineskip}
  \begingroup
  \setlength{\fboxsep}{10pt}\setlength{\fboxrule}{.6pt}%
  \noindent\fcolorbox{link!66!ink}{link!2!white}{%
    \begin{minipage}{\dimexpr\linewidth-2\fboxsep-2\fboxrule\relax}
    \refstepcounter{procedure}\label{#1}%
    {\bfseries\color{link}Algorithm~\theprocedure}\quad
    {\bfseries\color{ink}#2}\hfill{\small #3}\par
    \vspace{4pt}{\color{link!48!white}\hrule height .45pt}\vspace{5pt}%
    \setlength{\parskip}{3pt}%
    #4\par
    \end{minipage}}%
  \par\endgroup\addvspace{.7\baselineskip}\ignorespacesafterend
}{}
\NewDocumentEnvironment{algorithmbox}{m m m +b}{%
  \par\addvspace{.85\baselineskip}\begingroup
  \noindent\begin{minipage}{\linewidth}
    \refstepcounter{procedure}\label{#1}%
    {\color{ink}\hrule height .85pt}\vspace{5pt}%
    \hspace*{5pt}{\small\sffamily\bfseries\color{link}Algorithm~\theprocedure}%
    \quad{\bfseries\color{ink}#2}\hfill{\small #3}\hspace*{5pt}\par
    \vspace{5pt}{\color{ink!40}\hrule height .4pt}\vspace{5pt}%
    \hspace*{5pt}\begin{minipage}{\dimexpr\linewidth-10pt\relax}
      \setlength{\parindent}{0pt}\setlength{\parskip}{0pt}#4
    \end{minipage}\par\vspace{6pt}{\color{ink}\hrule height .85pt}%
  \end{minipage}\par\endgroup\addvspace{.7\baselineskip}\ignorespacesafterend
}{}
\newcommand{\algrow}[2]{%
  \noindent\begin{minipage}[t]{.23\linewidth}%
    \raggedright\small\sffamily\bfseries\noindent\strut\color{ink}#1\strut
  \end{minipage}\hfill
  \begin{minipage}[t]{.755\linewidth}%
    \raggedright\strut #2\strut
  \end{minipage}\par
}
\hypersetup{pdftitle={A Polynomial-Time Algorithm for NC\unichar{8304}\unichar{8323}-Avoid at Linear Stretch},
 pdfauthor={Karthik Gajulapalli and Sidhant Saraogi},linkcolor=link,citecolor=link,urlcolor=link,bookmarksnumbered=true}
\usepackage{array}
\setlist{leftmargin=*,itemsep=2pt,topsep=4pt}
\fancypagestyle{body}{\fancyhf{}
 \fancyhead[L]{\small\sffamily\color{ink}A Polynomial-Time Algorithm for \ThreeAvoid{} at Linear Stretch}
 \fancyhead[R]{\small\sffamily\color{ink}\thepage}
 }
\newcommand{\E}{\mathbb E}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\Range}{\operatorname{Range}}

\newcommand{\conv}{\operatorname{conv}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\bits}{\{0,1\}}
\newcommand{\signs}{\{-1,1\}}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\gap}{\mathcal J}

\newcommand{\FP}{\mathsf{FP}}
\newcommand{\bbone}{\mathbf 1}
\newcommand{\op}{\mathrm{op}}
\title{\color{ink}\bfseries A Polynomial-Time Algorithm for\\[3pt]\boldmath\ThreeAvoid{} at Linear Stretch}
\author{%
  Karthik Gajulapalli\\[2pt]
  \small University of Central Florida
  \and
  Sidhant Saraogi\\[2pt]
  \small Georgetown University
}
\date{\small 16 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We give a deterministic polynomial-time algorithm for \ThreeAvoid{} at linear stretch. The class \ThreeNC{} consists of \emph{three-local functions}, meaning that each output depends on at most three input bits. Given an \ThreeNC{} circuit $C\colon\bits^n\to\bits^m$, the algorithm finds a string outside the range of $C$ whenever $m\ge3.29458n$. This improves the polynomial-time bound of $O(n\log n)$ outputs. If no balanced output function has degree exactly two over $\F_2$, the optimal stretch $m=n+1$ suffices.

At the same stretch $m\ge3.29458n$, we break every demi-bits generator in \ThreeNC{}. In deterministic polynomial time we construct a test that rejects every $C(x)$ and accepts a $1-2^{-\Omega(m)}$ fraction of all $m$-bit strings. This also rules out pseudorandom generators in \ThreeNC{} at this stretch.

Both results follow from an online algorithm that uses a log-determinant potential to measure progress simultaneously against all possible preimages. The key is to lower bound the average progress over the two choices of the next output bit. Choosing the better bit yields the range avoidance algorithm, while analyzing the progress of a uniformly random bit yields the distinguisher.

\begin{center}
  \textbf{Use of AI and status of the proofs}
\end{center}
\noindent While working with Astra~6.3 on a different problem, we realized that the ideas we were developing were particularly well suited to \ThreeAvoid{}. Adapting those ideas led to the proof of our main theorem. Astra~6.3 also helped us draft and revise the manuscript.

The main ideas appear to us to be correct, and we are still working through the details. We are sharing this preliminary version because we believe the results are of interest, and we are preparing a more accessible exposition.
\end{abstract}
\mytableofcontents
\pagestyle{body}
\section{Introduction}\label{sec:intro}
Suppose we can describe every object we want to avoid using $n$ bits, while the objects themselves have length $m>n$. Counting tells us that some object has no such description. Can we construct one efficiently?

For example, a Boolean circuit with a short description specifies a much longer truth table. A string that escapes every such description is the truth table of a function requiring a larger circuit. Korten \cite{Kor,KorSurvey} showed how to cast a wide range of explicit construction problems in this form, including the construction of rigid matrices and Ramsey graphs. The common task is to find a string missed by a given decoder.

In the \emph{range avoidance problem} ($\mathsf{Avoid}$), introduced in the study of the empty pigeonhole principle by Kleinberg, Korten, Mitropolsky and Papadimitriou \cite{KKMP}, the decoder is a Boolean circuit $C\colon\bits^n\to\bits^m$. Given $C$, we must find
\[
                         y\in\bits^m\setminus\Range(C).
\]
A random guess succeeds with probability at least $1-2^{n-m}$. Even when this probability is close to one, how can a deterministic algorithm find a single such string?

\paragraph{Why three inputs per output?}
One approach is to restrict the decoder \cite{RSW,GLW,GGNS}. Write $\mathsf{NC}^0_k$ for the class of maps in which each output depends on at most $k$ input bits. For $k=2$, Guruswami, Lyu and Wang \cite[Theorem~3]{GLW} solved $\mathsf{Avoid}$ in deterministic polynomial time for every $m>n$. For $k=4$, the reductions of \cite{RSW,GLW} already put explicit constructions such as rigid matrices within reach of an algorithm for all $m>n$.

The difference between two and three inputs is visible in one truth table. On two bits, a balanced function is affine. For an unbalanced nonconstant function the rarer answer fixes both bits. Either way we can force a linear equation. On three bits the function $a+bc$ over $\F_2$ defeats this approach. Neither answer implies even one nontrivial affine equation. We show that even in this case a deterministic polynomial-time algorithm can find a missing string once $m\ge3.29458n$.

\paragraph{How many outputs suffice?}
We write $\ThreeAvoid[n,m]$ for $\mathsf{Avoid}$ restricted to \ThreeNC{} circuits with $n$ inputs and $m$ outputs. Following \cite{HLZ,LRZ}, we call $m$ the \emph{stretch}. At very large stretch the pigeonhole principle applies to the gates themselves. There are only $O(n^3)$ distinct functions of at most three input bits. Once two outputs coincide, we can set their bits differently.

Guruswami, Lyu and Wang \cite[Theorem~5]{GLW} gave an $\FP^{\mathsf{NP}}$ algorithm for stretch $O(n^2)$. In 2023, Gajulapalli, Golovnev, Nagargoje and Saraogi \cite[Theorems~2 and~16]{GGNS} gave the first nontrivial deterministic polynomial-time algorithms for general \ThreeAvoid{}, achieving stretch $O(n^2/\log n)$. They also showed why the stretch matters. With only $O(n^{2/3})$ extra outputs, \ThreeAvoid{} already has consequences for matrix rigidity \cite[Theorems~1 and~9]{GGNS}.

A line of work on data structure lower bounds brought the stretch close to linear. Korten, Pitassi and Impagliazzo \cite[Theorem~3]{KPI} obtained stretch $\widetilde O(n^{7/5})$ with an NP oracle. Guruswami, Lyu and Yuan \cite[Theorem~5]{GLY} used algorithms for refuting semi-random constraint satisfaction problems to obtain stretch $O(n\log n)$ in deterministic polynomial time. Kuntewar and Sarma \cite{KS} solved the monotone case for every $m>n$. For general \ThreeAvoid{}, Wittcop \cite{Wit} obtained linear stretch with an NP oracle and a conditional algorithm based on matrix signing.

Our algorithm reaches linear stretch unconditionally. It also works online, fixing each bit of the missing string before seeing the later gates.

\paragraph{From range avoidance to breaking generators.}
Suppose $C_1=C_2$. Any string beginning with $01$ solves \ThreeAvoid{}. In fact, we can recognize half of $\bits^m$ as missing simply by testing whether $y_1\ne y_2$. This test rejects every $C(x)$. With $k$ disjoint pairs of repeated outputs, testing whether any pair disagrees raises the acceptance probability on a uniform string to $1-2^{-k}$.

Such a test is a \emph{one-sided distinguisher}. Its distinguishing advantage is exactly the fraction of strings it accepts, since it rejects every generated string. Rudich's notion of a \emph{demi-bits generator} \cite{Rud} asks for security even against nondeterministic tests of this kind. Formally, $C$ is $(s,\varepsilon)$-secure if no nondeterministic circuit of size at most $s$ rejects every $C(x)$ and accepts at least an $\varepsilon$ fraction of $\bits^m$ \cite[Definition~2.1]{LRZ}.

The difficulty of recognizing missing strings is closely tied to the difficulty of finding them. Ren, Wang and Zhong \cite{RWZ} showed that the existence of demi-bits generators implies hardness of general $\mathsf{Avoid}$ for nondeterministic algorithms. In the other direction, how much distinguishing advantage can an efficient search algorithm give us?

For constant locality and stretch $n^{1+\epsilon}$, Huang, Li and Zhong \cite[Theorem~1.12]{HLZ} gave a subexponential-time algorithm describing a large subset of the complement of the range. Li, Ren and Zhong \cite[Corollaries~4.5 and~4.6]{LRZ} showed how to obtain a nondeterministic distinguisher from an $\mathsf{Avoid}$ algorithm at a constant-factor loss in stretch. The \ThreeAvoid{} algorithm of \cite{GLY} thus gave an attack at stretch $O(n\log n)$.

\subsection{Our Results}\label{sec:results}
Write $C(x)=(C_1(x),\ldots,C_m(x))$, where each $C_i$ is given by its truth table and the indices of at most three input bits. We assume $n\ge1$ and identify repeated inputs. If only a circuit with the locality promise is given, we can recover these tables in polynomial time.\footnote{Evaluate the circuit on all inputs of Hamming weight at most three. Each relevant variable has a pair of witnesses among these inputs, since all bits outside the support can be set to zero.} A function is \emph{balanced} if it is one on half its inputs, and \emph{affine} if it is a parity plus a constant over $\F_2$.

\begin{maintheorem}[Range avoidance at linear stretch]\label{main:online}
For $m\ge3.29458n$,
\[
                       \ThreeAvoid[n,m]\in\FP .
\]
\Cref{alg:avoid} works online. Upon receiving $C_i$, it outputs $y_i$ before seeing $C_{i+1},\ldots,C_m$. It guarantees $y\notin\Range(C)$ even if $C_i$ is chosen as a function of $y_1,\ldots,y_{i-1}$.
\end{maintheorem}

If all outputs are balanced and nonaffine, $m\ge2.29458n$ suffices. If no balanced output has degree exactly two over $\F_2$, $m=n+1$ suffices. These two cases account for the two terms in the general bound.

\paragraph{From one missing string to many.}
Testing equality with the string in \cref{main:online} gives advantage $2^{-m}$. The reduction of Li, Ren and Zhong \cite[Theorem~3.2 and Corollary~4.5]{LRZ} already gives a nondeterministic attack at stretch $O(n)$. Guess $t=\lceil3.29458n\rceil$ positions, run \cref{alg:avoid} on those outputs, and accept if $y$ agrees with its answer there. Every set of $t$ positions misses a pattern among the rejected strings. By Sauer--Shelah at most $\sum_{j<t}\binom mj$ strings are rejected, an exponentially small fraction for $m\ge3t$.

Can a deterministic test achieve this advantage at the stretch of \cref{main:online}?
\begin{maintheorem}[Breaking demi-bits generators in \ThreeNC{}]\label{main:demi}
Given an \ThreeNC{} circuit $C\colon\bits^n\to\bits^m$ with $m\ge3.29458n$, a deterministic polynomial-time algorithm constructs a Boolean circuit $D_C$ with
\[
 D_C(C(x))=0\quad\text{for every }x\in\bits^n,\qquad
 \Pr_{y\leftarrow\bits^m}[D_C(y)=1]\ge1-2^{-\Omega(m)}.
\]
The test processes $y$ in order. The algorithm also finds a string $y$ accepted by $D_C$. For balanced nonaffine output functions, stretch $m\ge2.29458n$ suffices.
\end{maintheorem}

For polynomial $m$ this violates demi-bits security against polynomial-size circuits for every fixed advantage threshold in $(0,1)$ and sufficiently large $n$. Since $D_C$ is deterministic, it also distinguishes the generator from uniform for \emph{any} seed distribution.

\paragraph{Remote Point.}
In \ThreeAvoid{}, $y$ must differ from each $C(x)$ in at least one coordinate. Remote Point asks for many differences \cite{HLZ}. When every $C_i$ is balanced and nonaffine and $m\ge3n$, our online algorithm finds $y$ with
\[
                     \min_{x\in\bits^n}d_H(y,C(x))>0.01842m,
\]
where $d_H$ counts differing coordinates. A deterministic polynomial-time algorithm certifies this inequality for a uniformly random $y$ with probability $1-2^{-\Omega(m)}$.
 See \cref{sec:distance}.

\paragraph{Why smaller stretch matters.}
Assuming one-way functions in $\mathsf{NC}^1$, Applebaum \cite[Corollary~9.7 and Remark~9.8]{App} constructs pseudorandom generators in \ThreeNC{} with stretch $n+\floor{n^\alpha}$ for every fixed $0<\alpha<1$. Extending \cref{main:demi} to these lengths would distinguish his generators. Finding one string outside the range would give only exponentially small advantage by equality testing.
For search, an algorithm at $n+\lceil n^{2/3}\rceil$ would have consequences for $\mathsf{NC}^1$ and matrix rigidity. We explain the difference in \cref{sec:copies}.

\subsection{Proof Overview}\label{sec:overview}
Suppose we have already fixed $y_1,\ldots,y_{i-1}$. The possible preimages are the solutions of
\[
                   C_1(x)=y_1,\ldots,C_{i-1}(x)=y_{i-1}.
\]
If we could count how many solutions give each value of $C_i(x)$, we would choose the less frequent bit and leave at most half. After $n+1$ steps there would be no solution. Reading the truth table of $C_i$ alone does not give these counts. If $C_i=C_1$, one count is zero even when the table is balanced.

Each halving step reduces the base-two logarithm of the number of solutions by at least one. We replace it by a nonnegative potential for each input $x$. At the stated stretch it starts below $m$ and decreases by at least one for every input satisfying the prefix, until a contradiction is found. A preimage of the final string would satisfy all $m$ equations, forcing its potential below zero.

\Cref{alg:avoid} maintains an affine space $A$ containing all possible preimages and a matrix $H$ that tracks information about pairs of input bits. In the search algorithm each step changes just one of them. The two examples below explain why we need both.

\begin{overviewalgorithm}{alg:avoid}{Online \ThreeAvoid{}}{\cref{main:online}}
\makebox[4.5em][l]{\textbf{Input}}The output functions $C_1,\ldots,C_m$ of an \ThreeNC{} circuit, given in order.\\
\makebox[4.5em][l]{\textbf{Output}}A string $y\notin\Range(C)$ under the stretch bounds in \cref{sec:results}.

\makebox[4.5em][l]{\textbf{Start}}Set $A=\F_2^n$ and $H=\diag(1,60/71,\ldots,60/71)$ of order $n+1$.

\textbf{For $i=1,\ldots,m$}, read $C_i$ and choose $y_i$ as follows.
\begin{itemize}[leftmargin=1.6em,label=\textcolor{link}{\small$\bullet$},itemsep=4pt,topsep=3pt]
\item \textbf{If $C_i$ is affine or unbalanced}, project $A$ onto the inputs of $C_i$. Choose a least frequent output bit $y_i$ on this projection. If it never occurs, complete $y$ arbitrarily and stop. Otherwise restrict $A$ by one independent affine equation that holds for every $x\in A$ with $C_i(x)=y_i$.
\item \textbf{If $C_i$ is balanced and nonaffine}, try both bits $b\in\bits$. For each $b$, use the four assignments with $C_i=b$ to compute a matrix update and a guaranteed decrease in potential (\cref{alg:matrix}). Set $y_i$ to the bit with the larger guarantee and apply its update to $H$.
\end{itemize}
Break ties by a fixed rule. Output $y_i$ before reading the next gate.
\end{overviewalgorithm}

\paragraph{A case where dimension suffices.}
For affine output functions the solutions form an affine subspace $A\subseteq\F_2^n$. It has $2^{\dim A}$ elements, so $\dim A$ is exactly the quantity we want. Gaussian elimination either produces a contradiction or reduces the dimension by one when we add an independent equation.

For unbalanced output functions we can keep an affine subspace \emph{containing} the solutions. Consider a function that is one exactly on
\[
                           110,\quad 101,\quad 011 .
\]
Choosing one implies the equation $x_1+x_2+x_3=0$. The equation also admits $000$, but including this extra point is harmless as long as the dimension decreases. To ensure independence from earlier equations, we apply the argument to the projection of the current subspace onto the three inputs (\cref{sec:affine}).

\paragraph{A case where dimension fails.}
Consider $Q(a,b,c)=a+bc$ over $\F_2$. Its zeros are
\[
                      000,\quad 001,\quad 010,\quad 111 .
\]
They span $\F_2^3$ affinely. Flipping $a$ gives the four inputs on which $Q=1$. Thus neither output value implies a nontrivial affine equation.

Write $x=(-1)^a$, $y=(-1)^b$, $z=(-1)^c$ and $T=1+y+z$. Since $T$ is negative exactly when $b=c=1$, the output sign is $f=(-1)^Q=x\sgn T$. It follows that
\[
            Q=0\ \Longrightarrow\ xT\in\{1,3\},\qquad
            Q=1\ \Longrightarrow\ xT\in\{-1,-3\}.
\]
This separation persists under averaging. Since $xT=x+xy+xz$, we only need the first moment $\E x$ and the second moments $\E xy,\E xz$ to distinguish distributions supported on the two sets of inputs. All three are entries of $\E[vv^\top]$ for $v=(1,x,y,z)^\top$.

\paragraph{What does the determinant measure?}
Start with a uniform input to $Q$. Record $\E x^2$, $\E T^2$ and $\E xT$ in a two-by-two matrix $M$. Initially $\E xT=0$ by independence. What changes when we learn the output sign $s=(-1)^Q$? Each pair $(y,z)$ still has probability $1/4$, since exactly one $x$ gives that sign. The four values of $|T|$ are still $3,1,1,1$. Now $xT=s|T|$, so the off-diagonal entry becomes $3s/2$.
\[
 \underbrace{M=\begin{pmatrix}1&0\\0&3\end{pmatrix}}_{\text{before seeing the output}}
 \qquad\text{and}\qquad
 \underbrace{M_s=\begin{pmatrix}1&3s/2\\3s/2&3\end{pmatrix}}_{\text{given output sign }s}.
\]
The new correlation reduces the determinant from $3$ to $3/4$ for \emph{either} answer. Taking logarithms turns this factor of four into an additive decrease of $\log 4$.

\paragraph{Why a tangent plane?}
Earlier gates may have changed the probabilities of the four pairs. We need a way to measure progress even when we do not know these probabilities. Recall that every tangent line to $\log t$ lies above the curve. Similarly, on positive definite matrices, every tangent plane to $\log\det$ lies above its graph. The vertical gap is therefore nonnegative.

In our example $M$ is the midpoint of $M_+$ and $M_-$. The height of \emph{any} tangent plane at $M$ equals its average height at the two endpoints. The log determinant drops by $\log 4$ from $M$ to either endpoint. Thus the average gap at the endpoints exceeds the gap at $M$ by exactly $\log 4$. At least one endpoint has gap at least $\log 4$, whatever plane we started with.

\paragraph{One potential for each possible preimage.}
Wainwright and Jordan \cite{WJ} use the log determinant of a moment matrix to bound entropy. Christiano \cite{Chr} uses it to regularize predictions in online local learning. For \ThreeAvoid{} we need a guarantee for \emph{each} input. We associate to $v=(1,x_1,\ldots,x_n)^\top$ the matrix $vv^\top$ with a diagonal correction. A single tangent plane of slope $H$ defines the potential of every input by its gap at that input's matrix.

The freedom to choose the next bit is crucial. For each answer at a balanced quadratic gate, we optimize the worst-case decrease over the four local assignments giving that answer. We change only the block of $H$ for this gate, so the guarantee holds for every extension to the other $n-3$ variables (\cref{lem:progress}). One answer can give zero progress. Our key estimate shows that, before rounding, the two optimal guarantees \emph{average} at least $\log(142/63)$ for every such gate and every current $H$ (\cref{lem:localestimate}).

\paragraph{Why the same calculation gives a distinguisher.}
At a balanced quadratic gate we compute both scores before seeing the bit. Their average is at least one after normalization. A fair bit gives at least one unit of progress in conditional expectation.

The example with three accepting inputs shows what can go wrong for the other gates. Choosing one forces a parity equation. Choosing zero leaves five points and forces none. A fair bit therefore gives only half a unit of affine progress. The key to the second theorem is to use the matrix on this same gate to supply the missing half. \Cref{sec:match} gives the local calculation.

\section{Preliminaries}\label{sec:prelim}
Two facts about positive definite matrices will let us analyze the algorithm on three inputs at a time. The first gives the slope of the tangent plane from the overview. The second describes what happens when we keep only the coordinates of one gate.

We use natural logarithms unless a base is displayed. For real matrices write $\ip U V=\tr(U^\top V)$. The notation $M\succ0$ means that $M$ is symmetric positive definite, and $M\succeq N$ means that $M-N$ is positive semidefinite. Binary linear algebra is over $\F_2$.

\paragraph{The slope of the log determinant.}
For $M\succ0$ and a symmetric direction $Y$, let $\lambda_i$ be the eigenvalues of $M^{-1/2}YM^{-1/2}$. Factoring out $M^{1/2}$ on both sides gives, whenever $M+tY\succ0$,
\[
  \log\det(M+tY)=\log\det M+\sum_i\log(1+t\lambda_i).
\]
If $Y\ne0$, at least one $\lambda_i$ is nonzero, so this proves strict concavity along every nonconstant line. The log determinant is also monotone in the matrix order, since $Y\succeq0$ implies $\lambda_i\ge0$ for every $i$. Differentiating at zero gives
\begin{equation}\label{eq:slope}
 \left.\frac{d}{dt}\log\det(M+tY)\right|_{t=0}
    =\sum_i\lambda_i=\tr(M^{-1}Y)=\ip{M^{-1}}Y .
\end{equation}

\paragraph{Eliminating the other coordinates.}
Put the coordinates we want to keep first. For a positive definite matrix $H$ in block form, define its \emph{Schur complement} $P$ by
\[
 H=\begin{pmatrix}A&C\\ C^\top&D\end{pmatrix},
       \qquad P=A-CD^{-1}C^\top .
\]
Completing the square gives
\[
 \begin{pmatrix}u\\v\end{pmatrix}^{\!\top}H\begin{pmatrix}u\\v\end{pmatrix}
   =u^\top P u+(v+D^{-1}C^\top u)^\top D(v+D^{-1}C^\top u).
\]
The change of variables on the right is triangular with determinant one. It gives
\begin{equation}\label{eq:block}
   \det H=\det D\det P,\qquad
   (H^{-1})_{11}=P^{-1},\qquad
   u^\top Pu=\min_v\begin{pmatrix}u\\v\end{pmatrix}^{\!\top}H\begin{pmatrix}u\\v\end{pmatrix} .
\end{equation}
For the inverse identity, the equations $Au+Cv=w$ and $C^\top u+Dv=0$ give $Pu=w$ after eliminating $v$. If no coordinates are eliminated, take $P=H$.

The minimum formula shows that the Schur complement of an average dominates the average of the Schur complements. Indeed, minimizing the average over one common $v$ can only give a larger value than minimizing each term separately. We use the determinant and inverse identities in \cref{sec:logdet} and the minimum formula in \cref{sec:algorithm}.

\section{The range avoidance algorithm}\label{sec:det}
We maintain an affine space over $\F_2$ and a positive definite real matrix. When choosing $y_i$, we update just one of them. If we discover that no input can give the prefix already chosen, we may output arbitrary bits thereafter.

\subsection{Affine and unbalanced output functions}\label{sec:affine}
We first prove the $n+1$ bound stated after \cref{main:online}. Suppose no balanced $C_i$ has degree exactly two over $\F_2$. Then each $C_i$ is affine or unbalanced. Indeed, the coefficient of $x_1x_2x_3$ in the multilinear representation of a three-bit function is the sum of its eight truth table entries over $\F_2$. This sum vanishes for a balanced function. Every balanced function on fewer than three inputs is affine.

Start with $A=\F_2^n$ and maintain the invariant that every solution of the equations fixed so far belongs to $A$. Project $A$ onto the inputs of $C_i$ and call the projection $S$. If $C_i$ is constant on $S$, choose the opposite value for $y_i$ and complete $y$ arbitrarily. If $C_i$ is affine and nonconstant on $S$, choose either bit $y_i$ and intersect $A$ with the hyperplane $C_i(x)=y_i$.

For unbalanced $C_i$ that is nonconstant on $S$, choose $y_i$ to be a least frequent value of $C_i$ on $S$. Let $j=\dim S$. If $j=3$, then $S=\F_2^3$ and at most three points give the chosen value. If $j=2$ or $1$, at most two or one do, respectively. In each case the at most $j$ points lie in an affine hyperplane of $S$. Impose its defining equation on $A$.

Gaussian elimination computes the projection and the new equation in polynomial time. Each step either gives a contradiction or decreases $\dim A$ by one. Hence $n+1$ outputs suffice. In the general case we use this procedure on the affine and unbalanced outputs only. We keep the equations separate from the remaining output functions, since substituting a parity can increase their locality.

\subsection{The log-determinant potential}\label{sec:logdet}
We now turn the two-by-two example of \cref{sec:overview} into a potential for all $n$ input bits. We want the initial potential to be $O(n)$ for every input and the change at each step to depend on that input only through the three bits read by the gate.

\paragraph{A matrix for each input.}
Represent a bit $a$ by the sign $(-1)^a$. For an input in signs let $v=(1,x_1,\ldots,x_n)^\top$. The entries of $vv^\top$ record the signs and their pairwise products. This matrix has rank one, so its determinant vanishes. Put $d=11/60$ and use
\begin{equation}\label{eq:noise}
 X_v=vv^\top+\diag(0,d,\ldots,d),\qquad
 H_0=\diag(1,\rho,\ldots,\rho),\qquad \rho=(1+d)^{-1}=60/71.
\end{equation}
The shift makes $X_v$ positive definite and preserves the pairwise products. Wainwright and Jordan \cite[Eq.~(12)]{WJ} shift the mean of $vv^\top$ in the same coordinates, with $d=1/3$, to bound entropy. Here $d$ controls both the initial potential and the separation between the two answers in \cref{lem:localestimate}. We take the first tangent plane at $H_0^{-1}$, the mean of $X_v$ under independent fair signs.

\paragraph{The gap below a tangent plane.}
For a positive scalar $t$, the tangent line to $\log t$ at $1$ has height $t-1$. The gap $t-1-\log t$ is nonnegative and vanishes at $1$. For a positive definite matrix $M$, the slope formula \eqref{eq:slope} gives the height at $X$ of the tangent plane to $\log\det$ at $M$,
\[
       \log\det M+\ip{M^{-1}}{X-M}.
\]
We store the slope $H=M^{-1}$. Subtracting $\log\det X$ from the height of the plane gives our potential for positive definite matrices of order $j$,
\[
 B(H,X)=\underbrace{\ip H X-\log\det H-j}_{\text{height of the tangent plane at }X}
           -\log\det X .
\]
This is the standard LogDet divergence $D_{\rm ld}(X,H^{-1})$ generated by $-\log\det$ \cite[Eq.~(2)]{KSD}. If $\lambda_1,\ldots,\lambda_j$ are the eigenvalues of $H^{1/2}XH^{1/2}$, then
$B(H,X)=\sum_k(\lambda_k-1-\log\lambda_k)$. Thus the scalar inequality gives $B(H,X)\ge0$, with equality exactly when $X=H^{-1}$.

\paragraph{Why the initial potential is linear in $n$.}
The first tangent plane has the same height at every $X_v$, since $H_0$ is diagonal and all the $X_v$ have the same diagonal. This height is $\log\det H_0^{-1}=n\log(1+d)$. Subtracting $x_i$ times the first row of $X_v$ from each variable row gives $\det X_v=d^n$. Hence
\begin{equation}\label{eq:initial}
         B(H_0,X_v)=n\log\frac{1+d}{d}=nb,\qquad b=\log(71/11).
\end{equation}
Although we keep track of all pairs of variables, a constant decrease per output will therefore suffice for linear stretch.

\paragraph{Computing the change in potential.}
Only $\ip H{X_v}$ involves both $H$ and the input. If we change a small block of $H$, only the corresponding block of $X_v$ matters. We can also compute the change in $\log\det H$ using a matrix of this same size.

Let $I$ consist of the constant coordinate and the three variables of $C_i$. Eliminate the other coordinates of $H$ and call the resulting Schur complement $P$. By \eqref{eq:block}, $P^{-1}=(H^{-1})_{I,I}$. Adding a symmetric matrix $W$ to the $I\times I$ block of $H$ replaces $P$ by $P+W$ and leaves the eliminated block unchanged. Thus the new matrix is positive definite exactly when $P+W\succ0$, and its determinant changes by the factor $\det(P+W)/\det P$. Writing $Z=(X_v)_{I,I}$, the decrease in $B(H,X_v)$ is
\begin{equation}\label{eq:drop}
 \Delta_P(W,Z)=\log\det(P+W)-\log\det P-\ip W Z
               = B(P,Z)-B(P+W,Z).
\end{equation}
Thus any two inputs agreeing on the three queried bits experience exactly the same drop. This is why eight assignments suffice.

\subsection{The update for one answer}\label{sec:update}
Fix an attainable output sign $s=(-1)^{y_i}$ and write $f(a)$ for the output sign on $a\in\signs^3$. Let $Z_a$ be the four-by-four block of $X_v$ on that assignment. If we knew the assignment $a$, we could make the last term $B(P+W,Z_a)$ in \eqref{eq:drop} zero by setting $P+W=Z_a^{-1}$. We know only the answer $s$.

The decrease in \eqref{eq:drop} is affine in $Z$. For any distribution on assignments giving $s$, with mean matrix $U$, the average decrease is $B(P,U)-B(P+W,U)\le B(P,U)$. Thus every such mean gives an upper bound on what we can guarantee for all assignments. We take the mean giving the smallest bound and fit the new plane to it.

\begin{algorithmbox}{alg:matrix}{Scoring an answer $s$}{\cref{alg:avoid}}
\algrow{Restrict}{Compute the Schur complement $P$ on the constant coordinate and the three gate inputs.}
\vspace{4pt}
\algrow{Choose a mean}{Find a mean $U_s$ attaining the minimum}
\begin{equation}\label{eq:local}
             V_s=\min\{B(P,U): U\in\conv\{Z_a:f(a)=s\}\}.
\end{equation}
\algrow{Return}{Score $V_s$ and update $W_s=U_s^{-1}-P$. Add $W_s$ to the indicated block of $H$ only if $s$ is chosen.}
\end{algorithmbox}

Equation~\eqref{eq:local} projects $P^{-1}$ onto the convex hull of the local matrices using the LogDet divergence. Such Bregman projections are standard in matrix learning \cite{DKJ,KSD}. The update sets the Schur complement to $U_s^{-1}$, so the new matrix is positive definite and the indicated block of its inverse is $U_s$.

The projection inequality gives the first part of the next lemma. The converse identifies the projection cost with the best score we can guarantee for the chosen answer.

\begin{lemma}[Best guaranteed decrease]\label{lem:progress}
For every $a$ with $f(a)=s$, $\Delta_P(W_s,Z_a)\ge V_s$. No update to the same block guarantees more for all such $a$.
\end{lemma}
\begin{proof}
By \eqref{eq:drop}, for $Z=Z_a$,
\[
 \Delta_P(W_s,Z)-V_s=\ip{P-U_s^{-1}}{Z-U_s}
       =\left.\frac{d}{dt} B(P,U_s+t(Z-U_s))\right|_{t=0}\ge0 .
\]
The segment is feasible and starts at a minimum. Conversely, the average decrease of any update $W$ on a distribution giving $U_s$ is
$V_s-B(P+W,U_s)\le V_s$.
\end{proof}

\paragraph{Why consider both answers together?}
We can now apply the midpoint argument from \cref{sec:overview} to the two minimizing means. For positive definite matrices $U,V$ write
\[
       \gap(U,V)=\log\det\tfrac{U+V}{2}
                  -\tfrac12\log\det U-\tfrac12\log\det V .
\]
This midpoint gap is the S-divergence \cite[Eq.~(1.3)]{Sra}. The tangent plane at $P^{-1}$ has the same average height at $U_+,U_-$ as at their midpoint. Thus
\begin{equation}\label{eq:average}
 \tfrac12(V_++V_-)=B(P,(U_++U_-)/2)+\gap(U_+,U_-)
                       \ \ge\ \gap(U_+,U_-).
\end{equation}
The right side depends on $P$ only through the two minimizing means. A lower bound valid for \emph{every} pair of means will work after any sequence of earlier gates.

\paragraph{Rational implementation.}
The exact update explains the proof. We compute a rational update $\widehat W_s$ and a nonnegative rational score $L_s$ with
\begin{equation}\label{eq:certified}
    \Delta_P(\widehat W_s,Z_a)\ge L_s\ge V_s-\eps
                 \qquad(f(a)=s),\qquad \eps=10^{-6}.
\end{equation}
We compare the $L_s$ and apply the corresponding rounded update. \Cref{sec:bits} proves that this takes polynomial time. It suffices to test the directional derivative above at the individual assignments.

\section{Why linear stretch suffices}\label{sec:algorithm}
\Cref{alg:matrix} tells us how much we can guarantee for each answer at the current gate. It leaves open the question that determines the stretch. \emph{Can both guarantees be arbitrarily small?}

One score can certainly be zero. Suppose the same balanced nonaffine gate appears twice in succession. If we chose $+1$ the first time, the exact update made the corresponding block of $H^{-1}$ equal to $U_+$. On seeing the gate again, $+1$ has score zero, since $B(U_+^{-1},U_+)=0$. In this example we can simply answer $-1$ and get a contradiction. We need an argument that works even when every gate is different.

\subsection{Why one answer always makes progress}\label{sec:cube}
For a balanced nonaffine gate, \eqref{eq:average} and \eqref{eq:certified} give
\[
   \underbrace{\max\{L_+,L_-\}}_{\text{decrease we can guarantee}}
       \ \ge\ \frac{L_++L_-}{2}
       \ \ge\ \underbrace{\gap(U_+,U_-)}_{\text{depends on two local means}}-\eps .
\]
The means $U_+,U_-$ can depend on every earlier choice. We will show that even if we choose the two means as close together as possible, one for each answer, their gap stays bounded away from zero. This will give the same minimum decrease at every step.

Let $\mu_+$ and $\mu_-$ be any two probability distributions on the three-bit cube, supported respectively on the inputs giving answers $+1$ and $-1$. Write $U$ and $V$ for the corresponding means of $Z_a$. The gap vanishes exactly when $U=V$. Can the same matrix describe both answers?

\paragraph{Equal moments force parity.}
If $U=V$, the two distributions agree on the joint law of any two input signs. Indeed, for signs $x_i,x_j$ and prescribed values $p,q\in\signs$,
\[
    \Pr[x_i=p,\ x_j=q]
        =\tfrac14\big(1+p\,\E x_i+q\,\E x_j+pq\,\E x_ix_j\big),
\]
and all three expectations are entries of the mean matrix. Fixing two bits leaves precisely the two endpoints of an edge of the cube. Thus, if $w(a)=\mu_+(a)-\mu_-(a)$, we have
\[
                     w(a)+w(a')=0
                \qquad\text{on every edge }\{a,a'\}.
\]
Start at a vertex of positive $\mu_+$ mass. The supports are disjoint, so $w$ is positive there. Crossing any edge reverses its sign and preserves its magnitude. Every vertex is reachable, so $w$ is nonzero everywhere and its sign gives the gate's answer at every vertex. A Boolean function that flips on every edge is parity or its complement. Both are affine. Conversely, the uniform distributions on the two parity classes agree on every pair of bits. This explains why we handle parity by Gaussian elimination.

\paragraph{From separation to linear stretch.}
Consequently $U\ne V$ for every balanced nonaffine gate. Strict concavity of $\log\det$ gives $\gap(U,V)>0$. The two sets of means are compact, all their matrices are positive definite, and there are only finitely many three-bit truth tables. Hence there is an absolute $c>0$ such that $\gap(U,V)\ge c$ for every such gate and every pair of distributions. In particular this holds for the two means chosen by the algorithm, whatever the earlier gates were.

By \eqref{eq:average} the better answer decreases the potential of every surviving input by at least $c$ before rounding. Using any fixed rational precision $0<\eps<\min\{1,c/2\}$ in \cref{sec:bits} retains a decrease of at least $c/2$. Each input starts with $n\log(71/11)$ matrix potential and $n$ dimensions. It can therefore survive at most
\[
                 n+\frac{2n\log(71/11)}{c}
\]
outputs. This already proves a deterministic polynomial-time algorithm at linear stretch. The rest of the section determines an explicit constant.

\subsection{How the decrease gives the stretch}\label{sec:stretchconstant}
For the stated stretch we need an explicit value of $c$. We give the calculation in \cref{sec:sharp} after showing how the estimate enters the proof.

\begin{lemma}[Separation of the two answers]\label{lem:localestimate}
For every balanced nonaffine three-bit gate and every pair of distributions on its two answer sets, the respective means $U,V$ of $Z_a$ satisfy
\[
               \gap(U,V)\ge\log(142/63).
\]
\end{lemma}

\begin{proof}[Proof of \cref{main:online} assuming \cref{lem:localestimate}]
For each balanced nonaffine gate, \eqref{eq:average} and \eqref{eq:certified} give
\begin{equation}\label{eq:meanbound}
          \tfrac12(L_++L_-)\ge \log(142/63)-10^{-6}>\gamma,
        \qquad \gamma=0.81269133 .
\end{equation}
The better answer therefore gives a decrease of at least $\gamma$. Dividing the initial matrix potential by this decrease bounds the number of balanced nonaffine gates that any input can survive. Adding the $n$ possible dimension drops gives
\[
 \underbrace{n}_{\text{affine or unbalanced}}+
 \underbrace{\frac{n\log(71/11)}{\gamma}}_{\text{balanced and nonaffine}}
       < 3.29458n .
\]
More precisely, for each input $x$ put
\begin{equation}\label{eq:slack}
     \Phi_x(A,H)=\dim A+\frac{B(H,X_v)}{\gamma},\qquad
     \frac{\log(71/11)}{\gamma}<\beta:=2.2945792 .
\end{equation}
The small margins can be checked using twenty terms of the series in \cref{sec:bits}. Writing $b=\log(71/11)$, we have $\log(142/63)-10^{-6}-\gamma>1.20\cdot10^{-9}$ and $\beta-b/\gamma>2.16\cdot10^{-8}$.

Initially $\Phi_x<(1+\beta)n$. Each answer either gives a contradiction or decreases $\Phi_x$ by at least one for every remaining preimage. A preimage after $m\ge3.29458n$ steps would have negative potential. The argument uses only the current gate and the past choices. With only balanced nonaffine outputs we can omit $\dim A$, giving $m\ge2.29458n$.
\end{proof}

The search algorithm only needs the larger score. The average in \eqref{eq:meanbound} will let us analyze a fair output bit in \cref{sec:demi}.

\subsection{The sharp bound for one gate}\label{sec:sharp}
In the example of $Q=a+bc$ in \cref{sec:overview}, the two conditional distributions were uniform. The proof must allow \emph{any} weights on the four assignments for each answer. Choose a fair answer sign $s$ and sample the inputs from $\mu_s$. Expectations below refer to this experiment. The off-diagonal moment $\E[xT\mid s]$ is at least $1$ for $s=+1$ and at most $-1$ for $s=-1$. To get the sharp constant we also use how the diagonal entry $\E T^2$ changes with the weights.

\paragraph{Which gates do we need to analyze?}
Up to permuting and negating inputs and negating the output, there are just three balanced nonaffine functions on three bits. In addition to $Q$, they are majority, which returns the value appearing at least twice, and the multiplexer, which uses its third bit to select one of the first two.

To verify the classification, there are $\binom84=70$ balanced truth tables. Fourteen are affine. For majority, the four inputs giving one form a radius-one Hamming ball around any of eight centers. For the multiplexer there are three choices of selector, two orders of data inputs and four choices of data signs. For $Q$ there are three choices of the input whose flip always flips the output, four exceptional settings of the other inputs and two output signs. The three families have respectively three, two and one inputs correlated with the output under a uniform assignment. Thus the $8+24+24$ tables are disjoint and exhaust the nonaffine cases.

\paragraph{Reducing the determinant bound to two coordinates.}
For $Q$, the example in \cref{sec:overview} uses only $x$ and $T=1+y+z$. We would like to replace each four-by-four matrix by its two-by-two matrix on these linear forms. More generally, for every full-row-rank matrix $R$,
\[
                          \gap(U,V)\ge\gap(RUR^\top,RVR^\top).
\]
Indeed a common invertible change of coordinates preserves $\gap$ since the determinant factors cancel. It therefore suffices to retain a principal block. Factor each determinant into that of the retained block and that of its Schur complement, eliminating the retained coordinates in \eqref{eq:block}. The Schur complement of the midpoint dominates the midpoint of the two Schur complements. By monotonicity and concavity of $\log\det$, the contribution of these complements to the gap is nonnegative.

For the two compressed matrices, suppose the first diagonal entry is always $a$. Let $b$ be the average second diagonal and $\Delta$ half the difference of the two off-diagonal entries. The average of the two determinants equals the determinant of the average minus $\Delta^2$. Since the geometric mean is no greater than the average and the determinant of the average is at most $ab$,
\begin{equation}\label{eq:two}
            1-\exp(-\gap(U,V))\ \ge\ \frac{\Delta^2}{ab}.
\end{equation}

\begin{proof}[Proof of \cref{lem:localestimate}]
For $Q$, retain $x$ and $T=1+y+z$. The diagonal addition in \eqref{eq:noise} contributes $d$ to the first entry and $2d$ to the second. Thus
\[
        a=1+d,\qquad b=\E T^2+2d,\qquad
        \Delta=\E sxT=\E|T|.
\]
Already $\Delta\ge1$ and $b\le9+2d$ give a positive constant in \eqref{eq:two}. These bounds lose information because the same assignments that make $T^2$ large also make $|T|$ large. In fact $|T|$ is one or three, so $|T|=(T^2+3)/4$. Completing the square gives
\begin{equation}\label{eq:square}
 \frac{\Delta^2}{ab}
   =\rho\left(\Delta-\frac b4+\frac{(\Delta-b/2)^2}b\right)
   \ge\rho\left(\frac34-\frac d2\right)=\frac{79}{142}.
\end{equation}
The choice of $d$ balances two effects. Increasing $d$ reduces the initial potential in \eqref{eq:initial}, but it also decreases the lower bound $(3/4-d/2)/(1+d)$ in \eqref{eq:square}.

For majority, retain the constant and $T=x+y+z$. Again $\Delta=\E|T|$, and the diagonal product is $\E T^2+3d\le(1+d)(\E T^2+2d)$ since $T^2\ge1$. The same square proves the bound.

For the multiplexer, $f=x$ when $z=1$ and $f=y$ otherwise. The identity $2f=(1+z)x+(1-z)y$ uses both data signs. Keeping all four coordinates, \cref{sec:mux} gives $1-\exp(-\gap(U,V))\ge0.559>79/142$. Input permutations and sign changes preserve the gap, and swapping the answers leaves it unchanged.
\end{proof}

\paragraph{Where the constant comes from.}
For the chosen $d$, the estimate on $Q$ is exact even if we optimize the update separately for each sign. Give $(y,z)$ probabilities $(19,30,30,41)/120$ in the order $(++,+-,-+,--)$, and set $x=s\,\sgn(1+y+z)$. For $w=(1,y,z)^\top$, put $M=\E ww^\top+\diag(0,d,d)$. Direct substitution gives $\E[sxw]=M\bbone/2$, where $\bbone$ is the all-ones vector. In the order $(x,w)$ the two mean matrices therefore have common diagonal blocks $1+d,M$ and opposite cross blocks $\pm M\bbone/2$. At their midpoint $S$,
\[
 \frac{\det U}{\det S}=\frac{\det V}{\det S}
       =1-\frac{\rho}{4}\bbone^\top M\bbone=\frac{63}{142}.
\]
Since $\ip{S^{-1}}U=\ip{S^{-1}}V=4$, at $P=S^{-1}$ these distributions give $B(P,U)=B(P,V)=\log(142/63)$. For either sign, averaging any proposed decrease over the corresponding distribution gives at most $\log(142/63)$ by \eqref{eq:drop}. This rules out a larger uniform guarantee for this potential and block size. Improving the stretch may still be possible by using how the successive matrices depend on earlier gates.

\section{Breaking demi-bits generators in \ThreeNC{}}\label{sec:demi}
\Cref{alg:avoid} chooses the next bit. The distinguisher must work with the bit it receives. We keep a running sum $S(y)$ of guaranteed decreases. If $y=C(x)$ the decreases for that particular $x$ telescope. On a uniform string their conditional means add up to at least $m$.

\begin{lemma}[Distinguishing from an average bound]\label{lem:tail}
At each step $i=1,\ldots,m$, using only $C$ and previously read bits, a deterministic procedure computes numbers $\ell_0,\ell_1\in[0,2]$ with $\ell_0+\ell_1\ge2$. It then reads $y_i$ and adds $\ell_{y_i}$ to $S(y)$, initially zero. Suppose $S(C(x))\le T$ for every $x$, where $T<m$. Then the test $D_C(y)=\bbone[S(y)>T]$ rejects every $C(x)$ and satisfies
\begin{equation}\label{eq:tail}
              \Pr_{y\leftarrow\bits^m}[D_C(y)=0]
                   \le \exp\!\left(-\frac{(m-T)^2}{2m}\right).
\end{equation}
Choosing a bit maximizing $\ell_a$ at each step produces a string accepted by $D_C$.
\end{lemma}
\begin{proof}
The bound on $S(C(x))$ gives rejection on the range. The greedy choices give $S(y)\ge m$. On a uniform string, $y_i$ is a fair bit conditional on the past. Thus the conditional expectation of $e^{\lambda(1-\ell_{y_i})}$ for $\lambda>0$ is
\[
 e^{\lambda(1-(\ell_0+\ell_1)/2)}
 \cosh\bigl(\lambda(\ell_0-\ell_1)/2\bigr)\le e^{\lambda^2/2}.
\]
Iterating gives $\E e^{\lambda(m-S)}\le e^{m\lambda^2/2}$. Apply Markov's inequality with $\lambda=(m-T)/m$.
\end{proof}

Truncating nonnegative bounds at two preserves the sum condition. If one bit is impossible, we give it bound two and the other bit zero. After reading an impossible bit we set all subsequent bounds to one. This convention keeps the number of steps fixed and never applies to $y=C(x)$.

\begin{proof}[Proof of \cref{main:demi}]
On a balanced nonaffine output, compute both matrix updates before reading $y_i$. For $s=(-1)^a$ use $\ell_a=\min(2,L_s/\gamma)$ and apply the update for the observed bit. By \eqref{eq:meanbound} the two bounds sum to at least two. If every output is of this kind, \cref{lem:tail} with $T=\beta n$ proves the result.

For the other gates, project $A$ onto the inputs and intersect the projection with each possible answer. Charge the drop in dimension on replacing this projection by the affine span of the corresponding set. For example, a split of four points into a singleton and three points gives scores two and zero. A split into two pairs gives one and one.

There is just one split for which the two dimension drops can sum to less than two, once balanced nonaffine gates are handled separately. Three points of the full cube span a plane and the other five span the cube. Here the scores are one and zero. \Cref{sec:match} proves that the matrix on these same three inputs supplies the missing unit in the sum of the scores. Apply both updates for the observed bit in this case.

For $y=C(x)$ the same $x$ remains in $A$ throughout. At a step using both updates their decreases add, since they change separate terms of $\Phi_x$. Thus $S(C(x))\le T=(1+\beta)n$ by \eqref{eq:slack}. For both choices of $T$,
\[
               m-T\ge \frac{0.0000008}{3.29458}\,m .
\]
Indeed $T/m$ is largest at the minimum allowed stretch in either case. \Cref{lem:tail} gives the acceptance probability and a greedy construction of an accepted string. The procedure is deterministic and runs in polynomial time, so we can unroll it into a polynomial-size Boolean circuit with $C$ fixed.
\end{proof}

\section{What changes near stretch one?}\label{sec:copies}
Applebaum \cite[Theorem~10.1]{App} gives an $\FP^{\mathsf{NP}}$ reduction from $\mathsf{Avoid}$ for expanding $\mathsf{NC}^1$ circuits to a single instance of $\ThreeAvoid[n,n+1]$ with quadratic gates. The following folklore reduction, used there for $\alpha=2/3$, explains why even $n+\lceil n^{0.99}\rceil$ would suffice. It preserves the gate tables.

\begin{lemma}[Independent copies]\label{lem:copies}
For fixed rational $0<\alpha<1$, $\ThreeAvoid[n,n+1]$ and $\ThreeAvoid[n,n+\lceil n^\alpha\rceil]$ reduce to one another in polynomial time with an NP oracle and one call to the other search problem.
\end{lemma}
\begin{proof}
Apply the algorithm for $\ThreeAvoid[n,n+1]$ to the first $n+1$ outputs of $C$ and extend the resulting string arbitrarily. This direction uses no oracle.

Conversely, given $C$ on $q$ bits with $q+1$ outputs, choose a fixed integer $d$ with $d(1-\alpha)\ge1$. Take $t=q^{d-1}$ copies on disjoint inputs. Their product has
\[
        n=q^d\quad\text{inputs and}\quad n+t\quad\text{outputs},
        \qquad t\ge\ceil{n^\alpha}.
\]
Keep the first $n+\ceil{n^\alpha}$ outputs, run the \ThreeAvoid{} algorithm, and extend the resulting string arbitrarily to length $n+t$. At least one block is outside the range of $C$, since preimages for all blocks could be concatenated. For each block $b$ ask the NP oracle whether there exists $x$ with $C(x)=b$. Return a block receiving a negative answer.
\end{proof}

For $\alpha=0.99$ take $q^{99}$ copies. Without the NP oracle we obtain a list containing a correct answer. Copies preserve the ratio $(q+1)/q$ before truncation. Korten and Yang \cite[Theorem~3]{KY} give a more general black-box barrier. In their model, amplifying one extra bit to a factor of two with polynomially many queries requires $\Omega(q/\log q)$ adaptive rounds.

\paragraph{Why rigidity leads to this regime.}
Gajulapalli, Golovnev, Nagargoje and Saraogi \cite[Theorems~1 and~9]{GGNS} relate \ThreeAvoid{} with $O(n^{2/3})$ extra outputs to constructing binary $N\times N$ matrices retaining linear rank after $\Theta(\sqrt N)$ edits per row. To see the scale, consider the map $(L,R)\mapsto LR$ for $N\times r$ and $r\times N$ factors. One would also need to add an error matrix to cover matrices near low rank.

Already each entry of $LR$ is a sum of $r$ products. To encode $ab+cd$, output $ab+e,cd+e$ with a fresh mask $e$. Either pair of the right parity is attainable. For $r\ge2$ put a mask on each edge of a tree with $r$ leaves and internal degrees three. Each leaf emits a product plus its mask. Each internal vertex emits the parity of its masks. Solving from the leaves inward realizes every output with the prescribed parity.

Each mask adds one input and one output. Encoding all entries for $r=\lfloor cN\rfloor$, $0<c<1/2$, thus gives $n=\Theta(N^3)$ inputs but only $N^2-2Nr=\Theta(n^{2/3})$ extra outputs. Even before encoding errors, the ratio tends to one. This is the obstacle to applying \cref{main:online} directly.

\phantomsection

\appendix
\section{Matching the stretch for unbalanced gates}\label{sec:match}
We verify the dimension count in \cref{sec:demi} and prove the estimate needed for a split into three and five points. All decisions use the current output function and the preceding bits.

\paragraph{The affine contribution.}
Let $S$ be the projection of $A$ onto the gate inputs and put $S_a=\{z\in S:C_i(z)=a\}$. If one part is empty use the impossible-bit convention in \cref{sec:demi}. Otherwise compute the untruncated score $\dim S-\dim\operatorname{aff}(S_a)$ and restrict $A$ to the inverse image of $\operatorname{aff}(S_a)$ on observing $a$. Here $\operatorname{aff}$ is the smallest affine subspace containing the indicated points. The projection onto $S$ is surjective, so this score equals the actual dimension decrease.

An affine gate nonconstant on $S$ gives one for each answer. For $\dim S\le2$, nonempty parts have sizes $(1,1)$, $(1,3)$ or $(2,2)$ up to order and give total two. In dimension three the affine span of at most two points has codimension at least two. The only remaining unbalanced split has sizes $(3,5)$ and gives total one.

\begin{lemma}\label{lem:minority}
Let $U,V$ be means of the matrices $Z_a$ over any distributions on the smaller and larger parts of a $(3,5)$ split of the cube. Then
\[
             \gap(U,V)\ \ge\ 2\log(5/4)>\gamma/2+10^{-6}.
\]
\end{lemma}
\begin{proof}
The three points span a plane. Negate inputs so its missing fourth point is all plus. If the plane equation involves all three bits, the form $T=1+x_1+x_2+x_3$ vanishes on the three points and has $|T|\ge2$ on the other five. Compress to $T$ as in \cref{sec:algorithm}. Its two second moments including the diagonal addition are $h=3d$ and at least $h+4$. The scalar gap increases with the ratio of the larger to the smaller, so it is at least
\[
              \tfrac12\log\frac{(h+2)^2}{h(h+4)}
                   =\tfrac12\log(2601/1001)>0.477 .
\]

Otherwise the plane has equation $x_i=x_j$, allowing $x_0=1$. Write $u,v$ for the other two signs and $w=(x_i+x_j)/2$. The form $w+u+v$ separates the omitted point from the three, while $x_i-x_j$ detects leaving the plane. Use the two sums of squares
\[
        F=(w+u+v)^2+17(x_i-x_j)^2,\qquad
        G=\tfrac12\big((w-u)^2+(w-v)^2\big).
\]
\Cref{tab:minority} gives the values before adding the diagonal noise. On the plane the three minority points have $(w,u,v)$ of mixed signs. Off the plane $w=0$.

\begin{table}[ht]\centering
\begin{tabular}{@{}lccc@{}}
\toprule
 & Three minority points & Omitted point & Off the plane\\
\midrule
$F$ & $1$ & $9$ & $\ge68$\\
$G$ & $\ge2$ & $0$ & $1$\\
\bottomrule
\end{tabular}
\caption{The form $F$ is large outside the minority. The form $G$ is largest on the minority.}\label{tab:minority}
\end{table}

A square of a linear form gains $d$ times the sum of squares of its nonconstant coefficients. Thus the common additions to $F,G$ are at most $(9/4+34)d<7$ and $5d/4<1/4$. The coefficient $17$ keeps the first addition below seven while making $F$ at least $68$ off the plane.

Let $q$ be the mass off the plane under the larger part's distribution. Put $t=\max_{z\ne0}z^\top Vz/(z^\top Uz)$ and let $s$ be the reverse maximum. Each maximum also bounds the ratio obtained by summing the numerator and denominator over several test vectors. Testing $t$ with $F$ and $s$ with $G$ gives
\[
 t\ge1+\frac{8+59q}{8}\ge\frac{16}{9}(1+4q),
       \qquad s\ge\frac{2+1/4}{q+1/4}=\frac9{1+4q}.
\]
Thus $st\ge16$. Make $U$ the identity and diagonalize $V$ by a common change of coordinates. The largest and smallest eigenvalues are $t$ and $1/s$. Each eigenvalue $\lambda$ contributes $\log\cosh(\tfrac12\log\lambda)$ to the gap. Keeping the two extremes and using evenness and convexity gives
\[
        \gap(U,V)\ge2\log\cosh\big(\tfrac14\log(st)\big)\ge2\log(5/4).
\]
\end{proof}
For a $(3,5)$ split, compute \cref{alg:matrix} on both answer sets and add $L_{(-1)^a}/\gamma$ to the affine score for answer $a$. By \eqref{eq:average}, \eqref{eq:certified} and \cref{lem:minority}, the two additions sum to at least one. Truncate the combined scores at two. On reading the answer apply both the affine restriction and its matrix update. This completes the missing step of \cref{main:demi}.

\section{The multiplexer calculation}\label{sec:mux}
We prove the last case of \cref{lem:localestimate}. The same calculation will be used in \cref{sec:distance}, so we allow the answer sign $s$ to differ from the gate sign $f$ with probability $e\le1/8$. The sign $s$ is fair and the distribution of the assignment may depend on $s$. We prove
\begin{equation}\label{eq:mux}
       1-\exp(-\gap(U,V))\ge 0.559-3.03 e .
\end{equation}
For the main theorem simply set $e=0$. Recall that $2f=(1+z)x+(1-z)y$. Our aim is to recover the correlation $\E sf$ by taking an inner product with a matrix.

Add $d$ to the constant coordinate's diagonal and multiply both matrices by $\rho=60/71$. A common positive semidefinite addition $E$ can only decrease the gap. Indeed, append an identity block to each matrix and compress by $[I\ \ E^{1/2}]$ using \cref{sec:algorithm}. Rescaling preserves the gap. Now each vertex has the form $(1-\rho)I_4+\rho vv^\top$. Rotate to coordinates
$((1+z)/\sqrt2,(1-z)/\sqrt2,x,y)$. Put $S=(U+V)/2$ and $D=(U-V)/2$ for the transformed matrices. Define
\[
 Z=\begin{pmatrix}1&0\\0&-1\end{pmatrix},\quad
 X=\begin{pmatrix}0&1\\1&0\end{pmatrix},\quad
 J=\begin{pmatrix}0&I_2\\I_2&0\end{pmatrix},
 \quad (m_0,t,u,a,b,c)=\rho\,\E(f,z,xy,fz,fxy,fzxy).
\]
All expectations use the mixture of the two conditional distributions. Expanding the outer product gives
\[
 S=\begin{pmatrix}I_2+tZ&C\\C^\top&I_2+uX\end{pmatrix},\qquad
 C=\frac1{\sqrt2}\begin{pmatrix}m_0+a&b+c\\ b-c&m_0-a\end{pmatrix}.
\]
The diagonal blocks of $D$ are multiples of $Z$ and $X$, respectively. We can therefore correct the diagonal blocks of $J$ without changing the pairing with $D$. The following correction allows us to complete squares in the denominator below. Set
$W=J+\diag(-bX,-aZ)/\sqrt2$. Then $\tr(DW)=2\sqrt2\,\rho(1-2e)$ because the diagonal correction is orthogonal to $D$ and $\E sf=1-2e$. Multiplication gives

\begin{align*}
 \tr(SWSW)-4
    ={}& -2(c-bt-au)^2-b^2(1-a^2-t^2)-a^2(1-b^2-u^2)\\
       &+4abtu+2m_0(m_0-abc).
\end{align*}
Since $s$ is fair, $|m_0|\le2\rho e$. Also $|a|+|t|=\max|a\pm t|\le \rho+|m_0|$ by $|f\pm1|=1\pm f$, and likewise $|b|+|u|\le\rho+|m_0|$. Each magnitude is at most $\rho$, so $a^2+t^2,b^2+u^2\le\rho^2+m_0^2<1$. For instance, at fixed sum the sum of squares is largest when one magnitude is as large as allowed. The first three terms are therefore nonpositive. Using $4|abtu|\le(\rho+|m_0|)^4/4$ gives
\begin{equation}\label{eq:muxden}
 \tr(SWSW)\le4+\rho^4(1+2e)^4/4+8\rho^2 e^2+4\rho^4 e
 \le17/4+6e .
\end{equation}
The last inequality follows by convexity and checking $e=0,1/8$.

Put $T=S^{-1/2}DS^{-1/2}$. Its eigenvalues lie in $(-1,1)$ since $S\pm D\succ0$. Frobenius Cauchy--Schwarz and scalar log concavity give
\[
 \tr(T^2)\ge\frac{\tr(DW)^2}{\tr(SWSW)},\qquad
 \gap(U,V)=-\tfrac12\log\det(I-T^2)\ge-2\log(1-\tr(T^2)/4).
\]
By \eqref{eq:muxden} the last bound is at least $-2\log(1-x_e)$, where $x_e=2\rho^2(1-2e)^2/(17/4+6e)$. Since $x_e\le x_0=8\rho^2/17$,
\[
 1-\exp(-\gap(U,V))\ge(2-x_0)x_e
 \ge(2-x_0)x_0\bigl(1-(4+24/17)e\bigr)\ge0.559-3.03e .
\]
The middle inequality follows by multiplying by $1+24e/17$ and comparing quadratics. The last follows from $(2-x_0)x_0>0.559$ and $(2-x_0)x_0(4+24/17)<3.03$. This completes the calculation.

\section{Computing the update with rational arithmetic}\label{sec:bits}
We describe an implementation of \eqref{eq:certified}. The same procedure permits any nonnegative rational cost $c_a$ on the allowed assignments, as needed in \cref{sec:distance}. Set every cost to zero for the main theorems. The argument works for any fixed rational $0<\eps<1$. For the explicit stretch we use $\eps=10^{-6}$.

For a distribution on the allowed assignments, let $U$ be its mean matrix and $c$ its mean cost. Minimize $B(P,U)+c$. As in \cref{lem:progress}, the difference between the drop plus $c_a$ and the current objective, for the unrounded update $U^{-1}-P$, is
\[
                  D_a=\ip{P-U^{-1}}{Z_a-U}+c_a-c .
\]
This is the directional derivative toward assignment $a$. All $D_a$ are rational at rational distributions. We only need them to be at least $-\eps/2$.

\paragraph{Finding a distribution.}
Every $U$ has eigenvalues in $[1/L,L]$ for $L=100$. At a vertex $\tr Z_a=4+3d$ and $\tr Z_a^{-1}=1+6/d$, by eliminating the constant coordinate. The spectral inequalities pass to averages. On any segment from $U$ to $Z_a$, the objective's second derivative at a point $Y$ is bounded by
\[
          \|Y^{-1}\|_{\op}^2\|Z_a-U\|_F^2\le16L^4=:C .
\]
Start at a vertex minimizing the linear part $\ip P{Z_a}+c_a$. This puts the objective within $8\log L$ of the minimum since only $-\log\det U$ varies beyond the linear part. If some $D_a<-\eps/2$, move a fraction $\eps/(2C)$ of the way toward this vertex $a$. Taylor's inequality gives a decrease of at least $\eps^2/(8C)$. The number of steps is therefore bounded independently of $P$. This conservative step size proves polynomial time. A line search can also accept any longer step with at least the same certified decrease.

\paragraph{Rounding without endangering positivity.}
Round $W=U^{-1}-P$ symmetrically to the nearest multiple of $h=\eps/(128L)$ in each entry and add $4hI_4$. By the row-sum bound the resulting correction lies between $0$ and $8hI_4$ in semidefinite order. This preserves positivity and increases the log determinant. The trace term costs at most $32hL=\eps/4$. Evaluate the objective from below within $\eps/4$ and subtract $3\eps/4$. If the result is negative use the zero update and score zero, which is valid since costs are nonnegative. Indeed, if $F=B(P,U)+c$ is the attained objective and $F_*$ its minimum, then the rounded drop plus cost is at least $F-3\eps/4$. Our computed bound before truncation belongs to $[F-\eps,F-3\eps/4]$ and hence is at least $F_*-\eps$. This proves \eqref{eq:certified}, including the version with costs.

\paragraph{Bit length.}
The rounded update is at most $(L+1)I_4$ in semidefinite order since $P\succ0$. Thus $0\prec H\preceq(1+m(L+1))I$. Its entries lie on a fixed rational grid determined by $H_0$ and $h$. Exact elimination has polynomial bit complexity by the minor formulas for inverses and Schur complements. The rational moves above add only a bounded number of denominator bits per step. To bound the logarithm of a positive rational, extract a power of two and use
\[
 \log a=2\sum_{\ell\ge0}\frac{u^{2\ell+1}}{2\ell+1},
 \qquad u=(a-1)/(a+1),\quad 1\le a\le2 .
\]
Here $0\le u\le1/3$. After $p$ terms the tail is at most $2u^{2p+1}/((2p+1)(1-u^2))$. Bound $\log 2$ in the same way, accounting for the sign and magnitude of its integer coefficient. This gives a rational interval of the required width in polynomial time, also when the penalty is zero.

\section{Finding a string far from the range}\label{sec:distance}
Suppose all outputs are balanced and nonaffine. Our goal is to force a disagreement with each input on more than $\delta m$ outputs. Instead of excluding assignments that disagree with an answer $s$, give them cost $\eta$ and allow all eight assignments. Thus $V_s$ becomes the minimum of $B(P,U)+\eta q_s$, where $q_s$ is the conditional probability of disagreement. By \cref{sec:bits} we have
\[
        \Delta_P(\widehat W_s,Z_a)+\eta\bbone[f(a)\ne s]
                   \ge L_s\ge V_s-\eps
\]
for every assignment. Put $e=(q_++q_-)/2$ for the two minimizing distributions. The midpoint identity gives $\tfrac12(V_++V_-)\ge\gap(U,V)+\eta e$.

\paragraph{How much can errors reduce the gap?}
As before take a fair answer sign $s$ and then draw the assignment from its conditional distribution. In the proof for $Q$ we used $sxT=|T|$. Each disagreement lowers the left side by $2|T|\le6$. Thus \eqref{eq:square} gives
\[
 1-\exp(-\gap(U,V))\ge\rho(3/4-d/2-6e)=(79-720e)/142 .
\]
The same argument works for majority. For the multiplexer \eqref{eq:mux} is stronger through $e=1/8$, after which the right side is negative. In all cases $\gap(U,V)\ge g(e):=-\log((63+720e)/142)$.

\paragraph{One penalty for the desired distance.}
Take $\delta=0.01842$ and $\eta=-g'(\delta)=720/(63+720\delta)$. Convexity gives $g(e)+\eta e\ge g(\delta)+\eta\delta$. Hence
\[
           \tfrac12(L_++L_-)\ge g(\delta)+\eta\delta-\eps
                       >\gamma':=0.79555 .
\]
Use scores $\ell_a=\min(2,L_{(-1)^a}/\gamma')$ and make the corresponding update. For any $y$ within $\delta m$ of $C(x)$, telescoping gives
\[
       S(y)\le\frac{n\log(71/11)+\eta\delta m}{\gamma'}<0.99994m
                              \qquad(m\ge3n).
\]
Both numerical bounds follow from the series in \cref{sec:bits}. Greedily choosing the larger score gives $S(y)\ge m$ online. By the tail calculation of \cref{lem:tail}, a uniform string passes the test $S(y)>0.99994m$ with probability $1-2^{-\Omega(m)}$. Every string passing the test is farther than $\delta m$ from the range.

\end{document}